\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage[left=31mm,right=31mm,top=29mm,bottom=30mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,66,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Shiwei Chen},
  pdftitle={The all-ones probability under limited independence},
  pdfsubject={Exact conditioning, sharp rates and lattice saturation}]{hyperref}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[lemma]{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}[2]{D(#1\Vert #2)}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\arcosh}{arcosh}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{\bfseries The all-ones probability under\\limited independence}
\author{Shiwei Chen\\[3pt]
  \small Nanjing Tech University, Nanjing 211816, China\\
  \small\href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}
  \quad\small\href{https://orcid.org/0009-0001-2523-700X}{ORCID 0009-0001-2523-700X}}
\date{December 19, 2026}

\begin{document}
\maketitle
\begin{abstract}
How much mass can a $k$-wise independent law of $n$ Bernoulli bits
place on the all-ones string? Conditioning on successes and applying
the classical square bound gives a family of binomial tails. We prove
that every maximizing tail identifies an exact reduction of the
extremal problem, even at a tie. The best resulting bound is within
a factor of $512$ of the optimum, uniformly in the length, degree and
bias. At fair bias the factor is $4$. We determine the exponential
rate, the stabilization length at fixed deficit up to a square-root
error, and the threshold at which the zeros of the discrete
extremizers depart from the doubled Krawtchouk law. On the
high-bias side we compute the rate of the excess above independence.
At small degrees a centered square has relative error of order at
most $k/(np(1-p))$, whereas one-sided perturbation can cost its square
root. We determine the first-order term under the integer spacing
constraint.
\end{abstract}

\section{The endpoint problem}\label{sec:intro}

Let $M(n,k,p)$ be the largest probability that all $n$ bits equal
one when each set of at most $k$ bits has the product Bernoulli law
of parameter $p$. Throughout, $0<p<1$ and $0\le k\le n$ are understood,
with $n,k$ integers. Degree zero imposes total mass alone, so
$M(n,0,p)=1$, including $n=0$. At $k=n$ we have $M=p^n$.
Write
\[
 q=1-p,\quad b=k\bmod 2,\quad m=\lfloor k/2\rfloor,\quad
 d=n-k,\quad L=n-b=d+2m.
\]
Two upper bounds will be central. Define
\begin{equation}\label{eq:bounds}
 F_j=F_j(d,p)=\Prob\{\Bin(d+2j,q)\le j\},\qquad
 B=\frac{p^n}{F_m},\qquad U=\frac{p^n}{\max_{0\le j\le m}F_j}.
\end{equation}
The square bound $B$ first removes the odd degree if present. The
bound $U$ first conditions on $k-2j$ specified successes and takes
the best square bound on the remaining bits. Both upper bounds
follow from Benjamini, Gurel-Gurevich and Peled
\cite[Theorem 23]{BGP}. The issue is how much of the conditional
optimum can be attained under the original constraints.

For example, at $(n,k,p)=(12,8,1/4)$ the first maximum is at
$J=1$. The exact values, certified in Appendix~\ref{app:checks}, are
\[
 M=\frac{7}{655360}<U=\frac{1}{77824}<B=\frac{1}{46666}.
\]
The improvement from $B$ to $U$ can be exponential. The loss from
$U$ to $M$ is bounded by a universal factor.

For fixed deficit write $R_n(d,p)=M(n,n-d,p)/p^n$, $n\ge d$.
Let $N_d(p)$ be the least $n$ from which $R_n(d,p)$ is constant.
Set $N_d(p)=+\infty$ if there is no such $n$.

\begin{theorem}[Exact conditioning and stabilization]\label{thm:reduce}
For every $J\in\arg\max_{0\le j\le m}F_j$,
\begin{equation}\label{eq:reduce}
 M(n,k,p)=p^{k-2J}M(d+2J,2J,p).
\end{equation}
If $p<q$ and $d\ge1$, let
\[
 J_0=\max\left\{0,\left\lceil\frac{p(d-1)}{q-p}\right\rceil-1\right\}.
\]
Then the earliest maximizing index is $\min(m,J_0)$ and
\begin{equation}\label{eq:horizon}
 \frac d{q-p}-O_p(\sqrt d)\ \le\ N_d(p)\ \le\ d+2J_0
       \ <\ \frac d{q-p}.
\end{equation}
The lower estimate holds for the last node $s$ of every optimal
omitted tuple on the infinite grid, as defined in
Section~\ref{sec:omitted}.
\end{theorem}

Equality in \eqref{eq:reduce} concerns optimal values. It supplies
no extension for an arbitrary conditional optimizer. In the example
above it reduces the computation from eight moments on twelve bits
to two moments on six bits.

\begin{theorem}[Uniform finite comparison]\label{thm:finite}
For every $n,k,p$ in the stated range,
\begin{equation}\label{eq:main}
 \boxed{\qquad U/512\ \le\ M(n,k,p)\ \le\ U\ \le\ B.\qquad}
\end{equation}
More explicitly, with absolute comparison constants and $a=p/q$
in the last line,
\begin{equation}\label{eq:orders}
 M(n,k,p)\asymp
 \begin{cases}
 B, & m\le L\min(p,q),\\
 p^n, & p\ge q,\ m\ge Lq,\\
 p^n a^{-d}\bigl(1+\sqrt{da(1-a)}\bigr), & p<q,\ m\ge Lp.
 \end{cases}
\end{equation}
For $p<q$ the lower estimate in the last line holds for every $k$.
\end{theorem}

Thus $-\log_2 U$ determines $-\log_2 M$ to within nine bits.
In contrast, $-\log_2 B$ can have error linear in $n$.
We use natural logarithms below, with $0\log 0=0$. Write $h$
for binary entropy and $D$ for the Bernoulli Kullback--Leibler
divergence, given by
\[
 h(x)=-x\log x-(1-x)\log(1-x),\qquad
 \KL{x}{y}=-h(x)-x\log y-(1-x)\log(1-y).
\]

\subsection{Three asymptotic scales}

A discrete dual vertex of degree $2m$ is a normalized polynomial
with $2m$ distinct grid zeros in adjacent pairs, as proved in
Section~\ref{sec:moment}. The competing square minimizes the
binomial expectation of a normalized polynomial square of degree
at most $2m$. We count zeros in failure coordinates, scaling both
location and mass by $1/L$ and counting multiplicities. For odd
$k$ these definitions refer to the reduced problem on $L$ bits.
Let $\Theta$ be uniform on $[0,\pi]$ and set
\begin{equation}\label{eq:lambda}
 A_s=q+(p-q)s,\quad D_s=2\sqrt{pq\,s(1-s)},\qquad
 \Lambda_t=\int_0^t\Law(A_s+D_s\cos\Theta)\dd s.
\end{equation}
A separate statistic measures the cost of replacing each adjacent
pair by a double root at its lower member. For $X\sim\Bin(n,p)$ let
\begin{equation}\label{eq:perturb}
 \mathcal R_{n,m,p}=
 \max_{\boldsymbol a}
 \frac{\E\prod_{i=1}^m(X-a_i)^2}
      {\E\prod_{i=1}^m(X-a_i)(X-a_i-1)} ,
 \qquad
 \substack{a_i\in\{0,\ldots,n-1\}\\ |a_i-a_j|\ge2\ (i\ne j)} .
\end{equation}
We use this ratio only when all denominators are positive.

\begin{theorem}[Rates, lattice saturation and rounding]\label{thm:asym}
Fix $p$ and suppose $n\to\infty$, $k/n\to\alpha=2t$.
Then
\begin{equation}\label{eq:rate}
 \lim -\frac{\log M(n,k,p)}{n}=
 \begin{cases}
 h(t)+t\log(q/p),&t\le\min(p,q),\\
 -2t\log p-(1-2t)\log q,&p<q,\ t\ge p,\\
 -\log p,&p\ge q,\ t\ge q .
 \end{cases}
\end{equation}
For $p<q$, $L\ge1$ and $m\ge Lp$,
\begin{equation}\label{eq:window}
 \frac M B\asymp_p
 \sqrt{\frac{1+d}{L}}\,\exp\{-L\KL{m/L}{p}\}.
\end{equation}

The square zero measure converges to $2\Lambda_t$. Every optimal
discrete vertex has the same limiting zero measure as the square
exactly when $t\le\min(p,q)$. Above this threshold the doubled
density exceeds one on an interval. The discrete limit is given in
Proposition~\ref{prop:lattice}.

For $p>q$, $d\ge1$ and $d/n\to\delta\in[0,\kappa]$, where
$\kappa=p-q$, put $A=(\kappa^{-1}+\kappa)/2$ and
$D=(\kappa^{-1}-\kappa)/2$. Then
\begin{align}
 \lim -\frac1n\log\left(\frac{M}{p^n}-1\right)
 &= I_p(\delta)=\int_\delta^\kappa
       \arcosh\left(\frac{1/u-A}{D}\right)\dd u,\label{eq:excess}\\
 I_p(\delta)&\sim\frac{2\sqrt 2}{3\kappa\sqrt D}
                   (\kappa-\delta)^{3/2}\quad(\delta\uparrow\kappa).
 \label{eq:onset}
\end{align}
In particular $I_p(0)=\log(p/q)$.

Finally, allowing the bias to vary, for $L\ge1$ and $m/(Lpq)\to0$,
\begin{equation}\label{eq:small}
 1\le B/M\le 1+O(m/(Lpq)).
\end{equation}
For $m\ge1$, $V=npq$ and $m/V\to0$, the sharp first-order cost in
\eqref{eq:perturb} is
\begin{equation}\label{eq:hermite}
 \mathcal R_{n,m,p}=1+\frac{\gamma_{m+1}}{2\sqrt V}+O(m/V),
\end{equation}
where $\gamma_{m+1}$ is the largest zero of the monic probabilists'
Hermite polynomial of degree $m+1$. The errors in
\eqref{eq:small} and \eqref{eq:hermite} are absolute.
\end{theorem}

\begin{theorem}[Fair bits]\label{thm:fair}
For every integer $r$ with $0\le 2r\le n$, put
$M_r=\sum_{j=0}^r\binom nj$. Then
\begin{equation}\label{eq:fair}
 \frac1{4M_r}\le M(n,2r,1/2)\le\frac1{M_r},\qquad
 M(n,2r,1/2)M_r=1-O(r/n)\quad(r=o(n)).
\end{equation}
\end{theorem}

The same factor applies to the optimal matched query power of
Construction C4 in \emph{Oracle Distillation} \cite{SC}. We prove
this in Section~\ref{sec:fair}. We do not claim optimality of the
constants $4$ or $512$.

\subsection{Relation to earlier results and proof outline}

The square estimate and the order $p^n$ for $m\ge Lq$ are due to
Benjamini, Gurel-Gurevich and Peled
\cite[Theorem 23 and Corollary 24]{BGP}. Applying their estimate
after conditioning gives $U$ immediately. We claim no novelty for
either upper bound. Peled, Yadin and Yehudayoff (PYY)
\cite[Theorem 1.1]{PYY} proved, for positive even $k$ at most a
small constant times $V-1$, a lower multiplier on $B$ of the form
\[
 \frac{c_3}{k}\exp\left(-\frac{c_2 k}{V_0((V-1)/k)}\right),
 \qquad V_0(x)=\exp\sqrt{\log x\log\log x}.
\]
Their Theorem 4.1 controls the perturbation in \eqref{eq:perturb}.
The four questions in \cite[Section 6, p.~25 of v3]{PYY} distinguish
the value of the original optimum, its ratio to the relaxed value,
similarity of the optimizers and the cost of perturbation. We return
to the scope of our answers in Section~\ref{sec:limits}.

Berend, Ernst, Kontorovich and Kumar \cite{BEKK} give the odd
reduction in (6), the binomial moment program and paired bases in
Section 3, including the earlier work of Boros and Pr\'ekopa, and
Bonferroni bounds and exact end intervals in Theorems 2.1--2.7.
In particular, for $2\le k<n$ they characterize $M=p^k$ by
$p\le 1/(d+1)$. Their end intervals include further exact formulas
on both sides. A change in the maximizing tail in \eqref{eq:bounds}
need not mark a change of optimal basis.

We use Hermann's reflection of weighted supports
\cite[Theorem 1 and Lemma 2]{Hermann} and several observations of
Osmonaj \cite{Osm}. In particular, omitted-node parity and
alternating interpolation appear in Section 3 of \cite{Osm}, spectral
trapping in (6.1), and the lowering operator and centered difference
of squares in the proof of Lemma 6.1. We give the details with our
normalizations. The link with Wiener interpolation discussed in
Section~\ref{sec:wiener} gives a prior route to a fixed-bias lower
bound. Our uniform comparison uses only finite binomial estimates.

The argument has two distinct steps. First a missing initial pair of
dual zeros forces the smallest eigenvalue of a compressed multiplication
operator to be at least one. Evaluating its characteristic polynomial
at one detects exactly the sign of a binomial increment. Second, in
the reduced problem a tridiagonal quadratic form controls the two
endpoint evaluations of a paired product. Alternating sums control
the form when the off-diagonal term has the unfavorable sign. These
steps prove \eqref{eq:reduce} and \eqref{eq:main}. Finite estimates
then give the horizon and the rates. The zero laws require extra
information because even a single exceptional omitted site can
affect the excess in \eqref{eq:excess}.

\section{The moment problem and its two upper bounds}\label{sec:moment}

\subsection{Dual vertices and equality of the optima}

Averaging over permutations preserves the endpoint probability.
Conditional on the success count $X$, a uniformly chosen subset of
size $X$ gives the corresponding exchangeable law. The probability
of successes on a given $i$-set is $\E\binom Xi/\binom ni$.
Inclusion-exclusion recovers every pattern of at most $k$ bits.
Thus feasibility is precisely agreement through degree $k$ with
$\Bin(n,p)$, since the binomial polynomials form a basis. In failure
coordinates the reference law is $\Bin(n,q)$. Denote expectation
under $\Bin(n,p)$ by $\E_{n,p}$.

\begin{lemma}\label{lem:vertex}
One has
\[
 M(n,k,p)=\min_f\E_{n,p}f(X),\qquad
 \deg f\le k,\quad f(n)=1,\quad f(i)\ge0\quad(0\le i<n).
\]
A minimizer can be taken with $k$ distinct grid zeros. From the right
the zeros occur in adjacent pairs, with a final singleton at zero in
odd degree. Any such minimizing vertex yields an attaining law by
interpolation, allowing zero weights.
\end{lemma}
\begin{proof}
Every feasible $f$ majorizes the endpoint indicator on the grid.
Its objective sublevels are compact because all reference masses are
positive and the grid evaluations determine $f$. At a minimizer
with fewer than $k$ zeros, a nonzero polynomial of degree at most $k$
can vanish at the zeros and at $n$. Both signs of a small perturbation
by it are feasible, hence its expectation is zero. Continue along
one sign until a new grid value vanishes. Compactness guarantees
such a boundary. Repetition yields a minimizer with $k$ distinct
zeros. A negative interval between consecutive roots can contain no
integer. In odd degree the negative interval left of the first root
also contains no grid site. These sign constraints give the pairing.

Let $S$ consist of the zeros and $n$, and let $\ell_t$ be the
cardinal polynomials on $S$, so $\ell_t(u)=\ind_{\{u=t\}}$ there.
The weights $w_t=\E_{n,p}\ell_t(X)$ represent the required moments
by interpolation. For each $t\ne n$, adding a small positive multiple
of $\ell_t$ to $f$ is feasible, so $w_t\ge0$. Also $\ell_n=f$ and
$w_n\ge p^n>0$. The weights sum to one and give the claimed law.
\end{proof}

In odd degree one can write a minimizing vertex as
$f(x)=(x/n)g(x-1)$, with $g$ feasible on the smaller grid. Conversely
each feasible $g$ lifts by this formula. Using
$x\Pr(X=x)=np\Pr(\Bin(n-1,p)=x-1)$ gives
\begin{equation}\label{eq:odd}
 M(n,k,p)=p^b M(L,2m,p).
\end{equation}
In particular $k=1$ reduces to degree zero.

\subsection{Orthogonal polynomials and compression}

For $0\le j\le s$ define the Krawtchouk polynomial $K_j^s(x)$ by
\[
 K_j^s(x)=[z^j]G_s(x,z),\qquad
 G_s(x,z)=(1+qz)^x(1-pz)^{s-x}.
\]
When the parameter changes, the probabilities in this definition
change with it. The leading coefficient is $1/j!$, by expanding the
exponential of $x\log((1+qz)/(1-pz))$. The expected product at
$z,w$ under $\Bin(s,p)$ is $(1+pqzw)^s$. Hence these polynomials
are orthogonal, with
\[
 h_j=\norm{K_j^s}^2=\binom sj(pq)^j,\qquad
 K_j^s(s)=\binom sj q^j,\qquad v_j=K_j^s(s)/\sqrt{h_j}.
\]
Differentiation gives
\[
 (x-sp)G_s=(1+(q-p)z-pqz^2)\partial_zG_s+spqzG_s.
\]
In the orthonormal basis, multiplication by $x$ has diagonal
$sp+j(q-p)$ and entry $\sqrt{j(s+1-j)pq}$ on edge $(j-1,j)$.

For $1\le l\le s$, the compression to degrees below $l$ has
simple eigenvalues in $[0,s]$. The Rayleigh quotient gives the
inclusion and the nonzero off-diagonal entries determine an
eigenvector from its first coordinate. For an eigenvalue $\rho$
and eigenpolynomial $Q$, the polynomial $(x-\rho)Q$ is orthogonal
to all degrees below $l$, hence a multiple of $K_l^s$. This proves
that the monic characteristic polynomial is $l!K_l^s$.

For $W=\sum_{j=0}^m v_j^2$ with $m\le s$, Cauchy--Schwarz gives
\begin{equation}\label{eq:square}
 \min_{\deg Q\le m,\ Q(s)=1}\E_{s,p} Q^2
 =\frac1W=\frac{p^s}{\Pr\{\Bin(s,q)\le m\}}.
\end{equation}
The coefficient vector at equality is $v/W$. Squares are feasible
for the dual of degree $2m$ whenever $2m\le s$.

\subsection{Conditioning and the binomial increments}

Condition on $k-2j$ prescribed successes. This event has probability
$p^{k-2j}$ and any remaining $2j$ coordinates retain their product
law by division of probabilities. Thus
\begin{equation}\label{eq:cond}
 M(n,k,p)\le p^{k-2j}M(d+2j,2j,p)\le p^n/F_j.
\end{equation}
This also holds at $j=0$. Taking the minimum proves the upper
bounds. For $j\ge1$, $s=d+2j$ and $Y\sim\Bin(s-2,q)$, two extra
trials give
\begin{align}
 F_j-F_{j-1}
 &=p^2\Pr(Y=j)-q^2\Pr(Y=j-1)\notag\\
 &=\frac{q}{j}\Pr(Y=j-1)\bigl((s-1)p-j\bigr).\label{eq:increment}
\end{align}
The sign is that of $p(d-1)-(q-p)j$. For $d\ge1$, $p<q$ this
gives $J_0$ in Theorem~\ref{thm:reduce}, including a tie when
$p(d-1)/(q-p)$ is a positive integer. For $d\ge1$, $p\ge q$,
$m$ is a maximizer, and all indices tie when $p=q$ and $d=1$.
For $d=0$, $F_0=1$ is the unique maximum.

\section{When conditioning is exact}\label{sec:exact}

\begin{lemma}\label{lem:step}
Let $s=d+2j$ and $j\ge1$. If $j\ge(s-1)p$, then
$R_s(d,p)=R_{s-2}(d,p)$. Moreover, if an optimal vertex on
the success grid is positive at zero, then $j\le(s-1)p$.
\end{lemma}
\begin{proof}
By \eqref{eq:cond}, $R_s\le R_{s-2}$. If a minimizing vertex
vanishes at zero, it has the pair $0,1$. Factor it as
$x(x-1)g(x-2)/(s(s-1))$. The remaining polynomial is feasible
on the smaller grid. Applying binomial size bias twice gives
$M(s,2j,p)\ge p^2 M(s-2,2j-2,p)$.

Otherwise fix a minimizing vertex positive at zero. Equality in its
majorization forces an attaining count law $\mu$ to have no mass
at zero. The probability
\[
 \nu(x)=\frac{s-x}{sq}\mu(x)
\]
is supported on $[1,s-1]$ and agrees with $Y\sim\Bin(s-1,p)$
through degree $2j-1$. In particular
\begin{equation}\label{eq:ray}
 \E[(Y-1)P(Y)^2]=\int(x-1)P(x)^2\dd\nu(x)\ge0
 \qquad(\deg P<j).
\end{equation}
This is the support test of \cite[(6.1)]{Osm} on the tilted law.
All eigenvalues of the corresponding compression are at least one.
Using the characteristic polynomial computed above,
\[
 0\le\frac{K_j^{s-1}(1)}{K_j^{s-1}(0)}
    =1-\frac{j}{(s-1)p}.
\]
Indeed each root $\rho$ contributes $1-1/\rho$ to the ratio.
The displayed evaluation follows from $G_{s-1}$, and proves the
second assertion.

Only equality $j=(s-1)p$ remains. Write $K=K_j^{s-1}$.
Then $P(x)=K(x)/(x-1)$ is a polynomial of degree $j-1$.
Orthogonality makes \eqref{eq:ray} an equality, so $\nu$ is
supported on zeros of $K$, including the possible site $1$.
The original law is supported there and at $s$. All roots of $K$
are at most $s-1$, so $(K(x)/K(s))^2$ integrates against $\mu$
to exactly its endpoint mass. By moment matching this square
attains the discrete minimum. Equations \eqref{eq:square} and
\eqref{eq:increment} now give
\[
 R_s=1/F_j=1/F_{j-1}\ge R_{s-2}.
\]
This covers a tie even when the chosen vertex has no initial pair.
\end{proof}

For $d\ge1$, all increments after any maximizing $J$ are
nonpositive. Iteration of Lemma~\ref{lem:step} and \eqref{eq:odd}
prove \eqref{eq:reduce}. For $d=0$ independence gives the identity
directly. When $p<q$, $d\ge1$, the choice $J=J_0$ is available
from $n=d+2J_0$ onward. Hence $N_d(p)\le d+2J_0$, and
$J_0<pd/(q-p)$ proves the strict upper bound in \eqref{eq:horizon}.
For $d=1$ this gives $N_1(p)=1$. We prove the lower bound in
Section~\ref{sec:horizon}.

\section{A uniform endpoint inequality}\label{sec:finite}

We prove \eqref{eq:main} by comparing a pair product with the
square optimum at the length selected by Theorem~\ref{thm:reduce}.
In this section we work at length $n$ and even degree $2m$. Set $W=\sum_{j=0}^m\binom nj(q/p)^j$, so
$1/W=p^n/F_m$ with $d=n-2m$.

\begin{lemma}\label{lem:local}
If $m\le n\min(p,q)$ or if $p\ge q$, then
$M(n,2m,p)\ge 1/(512W)$.
\end{lemma}

\subsection{The tridiagonal form}

The case $m=0$ is exact. First assume $1\le m\le n\min(p,q)$.
Up to normalization every paired vertex is $P(x)P(x+1)$, where
the roots of $P$ are the upper members of the pairs. To retain both
endpoint evaluations, use the polynomials for one more trial but
the norms for $n$ trials. Write
\[
 N=n+1,\qquad r=q/p,\qquad x_j=\frac j{N-j},\qquad
 P=\sum_{j=0}^m y_j K_j^N/\sqrt{h_j},\qquad h_j=\binom nj(pq)^j .
\]
Put $v_j=\binom nj q^j/\sqrt{h_j}$, $a_j=1+x_j$,
$e_j=1-x_j/r$, $e=e_m$ and $\lambda=Nq$. In particular
\[
 x_m\le\min(r,1/r),\quad 0<e\le e_j\le1,\quad
 \lambda\ge1,\quad \sum_{j=0}^m v_j^2=W.
\]
The generating functions give, with $K_{-1}^n=0$,
\[
 K_j^N(x)=K_j^n(x)-pK_{j-1}^n(x),\qquad
 K_j^N(x+1)=K_j^n(x)+qK_{j-1}^n(x).
\]
By orthogonality and $h_{j-1}/h_j=x_j/(pq)$,
\begin{align}
 E&=\E_{n,p}[P(X)P(X+1)]\notag\\
 &=\sum_{j=0}^m(1-x_j)y_j^2+
    (\sqrt r-1/\sqrt r)\sum_{j=1}^m\sqrt{x_j}\,y_{j-1}y_j,
       \label{eq:gram}\\
 P(n+1)&=\sum_{j=0}^m v_j a_j y_j,\qquad
 P(n)=\sum_{j=0}^m v_j e_j y_j.\label{eq:endpoints}
\end{align}
A bound $P(n)P(n+1)\le C WE$ implies the desired lower
estimate with factor $C$ for that vertex.

\subsection{Summation by parts away from the mean}

Suppose $e\sqrt\lambda\ge1/2$. Set $v_{-1}=0$ and write
$ve=(v_j e_j)_{j=0}^m$, $va=(v_j a_j)_{j=0}^m$. We have
\[
 v_j^2 e_j=v_j^2-v_{j-1}^2,\qquad
 0\le e_j-e_{j+1}=\frac{N}{r(N-j)(N-j-1)}
                    \le\frac4\lambda\quad(j<m).
\]
Here $N-j-1\ge N/2$. Put $Z=\norm{ve}_2/\sqrt W$ and
$R=v_m^2/W$. Summing the first identity gives
$R=\sum_j v_j^2 e_j/W\le Z$. Summation by parts a second time gives
\begin{equation}\label{eq:parts}
 Z^2=eR+\frac1W\sum_{j<m}v_j^2(e_j-e_{j+1})
        \le eZ+4/\lambda,\qquad
 Z\le e+2/\sqrt\lambda\le5e.
\end{equation}
Also $\norm{va}_2\le2\sqrt W$.

For a sequence $c$ define $S_j(c)=\sum_{i=0}^j(-1)^{j-i}c_i$.
If $c$ is nonnegative and increasing, then $0\le S_j(c)\le c_j$
by pairing consecutive terms. This applies to $va$ and to $v$.
Writing $e_i=e_j+\sum_{l=i}^{j-1}(e_l-e_{l+1})$ yields
\[
 |S_j(ve)|\le v_j e_j+\frac4\lambda\sum_{l<j}v_l.
\]
Indeed the inner alternating sum ending at $l$ has absolute value
$S_l(v)$. Since $e_i=(Nq-i)/(q(N-i))\ge(m-i)/\lambda$,
\[
 \frac{v_{j-t}}{v_j}=\prod_{i=j-t+1}^j\sqrt{1-e_i}
       \le\exp\left(-\frac{t(t-1)}{4\lambda}\right)
       \quad(1\le t\le j).
\]
The sum of the upper bounds is at most
$1+\int_0^\infty\exp(-u^2/(4\lambda))\dd u
 =1+\sqrt{\pi\lambda}\le3\sqrt\lambda$.
Consequently
\begin{equation}\label{eq:alt}
 \norm{S(va)}_2\le 2\sqrt W,\qquad
 \frac{\norm{S(ve)}_2}{\sqrt W}
   \le Z+\frac{12}{\sqrt\lambda}\le29e.
\end{equation}

If $r\le1$, using $\sum_{j=1}^m|y_{j-1}y_j|\le\norm y_2^2$ in
\eqref{eq:gram} gives
\[
 E\ge(1-\sqrt{x_m/r})(1+\sqrt{rx_m})\norm y_2^2
       \ge(e/2)\norm y_2^2.
\]
The endpoint formulas and \eqref{eq:parts} imply
$|P(n)P(n+1)|\le10eW\norm y_2^2\le20WE$.

If $r\ge1$, write $D_0=1-x_m$. The cross coefficients are in
$[0,D_0]$ because
\[
 D_0-(\sqrt r-1/\sqrt r)\sqrt{x_m}
     =(1-\sqrt{rx_m})(1+\sqrt{x_m/r})\ge0.
\]
Moreover $e\le1-x_m^2\le2D_0$. Set $y_{-1}=y_{m+1}=0$.
On each edge, including both boundary edges, one has
$(u^2+v^2)/2+\min(0,uv)\ge(u+v)^2/4$. Thus
\begin{align*}
 E&\ge D_0\left(\sum_{j=0}^m y_j^2+
                     \sum_{j=1}^m\min(0,y_{j-1}y_j)\right)\\
  &\ge\frac e8\sum_{j=0}^m(y_j+y_{j+1})^2 .
\end{align*}
We discarded the nonnegative left boundary square. Since
$S_j(c)+S_{j-1}(c)=c_j$ with $S_{-1}=0$, we have
$\sum c_j y_j=\sum S_j(c)(y_j+y_{j+1})$.
Applying \eqref{eq:alt} twice gives
\[
 |P(n)P(n+1)|\le2\cdot29eW\sum_{j=0}^m(y_j+y_{j+1})^2
                 \le464WE .
\]
This explains why the sign change of the cross term costs only an
absolute factor.

\subsection{The central strip}

Assume $e\sqrt\lambda<1/2$. Here the independent law suffices once
$F_m\ge1/192$. Write $x=m/n$, $\Delta=nq-m\ge0$, and let
$Y\sim\Bin(n,x)$. Its mode is $m$, by the ratio of consecutive
probabilities. Since $\operatorname{Var}Y\le m$, Chebyshev's
inequality puts at least $3/4$ of the mass within $2\sqrt m$ of $m$.
There are at most $4\sqrt m+1$ integers there, so
$\Pr(Y=m)\ge1/(8\sqrt m)$. For $0\le l\le\sqrt m/2$ integral,
\[
 \frac{\Pr(Y=m-l)}{\Pr(Y=m)}
 =\prod_{i=0}^{l-1}\frac{1-i/m}{1+(i+1)/(n-m)}
 \ge\prod_{i=0}^{l-1}\left(1-\frac{2(i+1)}m\right)
 \ge\frac14 .
\]
Indeed $n-m\ge m$, and for $l\ge1$ one has $m\ge4$ and
$l(l+1)/m\le3/4$. Thus the retained interval has mass at least
$1/64$, including the cases when it contains only the mode.

Changing parameter from $x$ to $q$ at $m-l$ incurs logarithmic loss
\begin{equation}\label{eq:loss}
 n\KL{x}{q}+l\log\frac{(n-m)q}{mp}
 \le\frac{\Delta^2}{npq}+\frac{l\Delta}{mp}.
\end{equation}
For the first term apply $\log z\le z-1$ to both logarithms in
the divergence. For the second use $(n-m)q=mp+\Delta$.
Solving for $m$ gives
\[
 m=\lambda\frac{1-e}{1-eq},\qquad
 \Delta\le\lambda-m=\frac{\lambda ep}{1-eq}.
\]
Since $N/n\le3/2$, $e<1/2$ and $p\le(1-q/2)^2$, we get
\[
 \frac{\Delta^2}{npq}
 \le\frac Nn\,\lambda e^2\frac{p}{(1-eq)^2}\le\frac38,\qquad
 \frac{l\Delta}{mp}\le\frac{le}{1-e}\le\frac12 .
\]
The last step uses $e/(1-e)\le1/\sqrt\lambda$ and $m\le\lambda$.
The likelihood loss factor is at most $\exp(7/8)<3$. This proves
$F_m\ge1/192$ and $p^n\ge1/(192W)$.

For completeness, when $p\ge q$ and $m\ge nq$, one can bound
$F_m$ without any restriction on $e$. If $Nq<1$ then
$p^n\ge\exp(-2nq)>\exp(-2)$, by integrating $1/(1-u)$ for
$0\le u\le q\le1/2$. Otherwise $Z=nq-\Bin(n,q)$ has variance
$\sigma^2=npq\ge1/4$ for $n\ge1$. Expanding the fourth power of
the centered sum, each individual fourth moment is bounded by its
variance and the pair terms sum to at most $3\sigma^4$. Thus
$\E Z^4\le\sigma^2+3\sigma^4\le9\sigma^4$. H\"older's inequality
gives $\E|Z|\ge\sigma^3/(\E Z^4)^{1/2}\ge\sigma/3$.
Since $\E Z_+=\E|Z|/2$, Cauchy--Schwarz yields
$\Pr(Z>0)\ge1/36$. In both cases $F_m\ge1/36$.
This completes the proof of Lemma~\ref{lem:local}.

\begin{proof}[Proof of \eqref{eq:main}]
Restore the original parameters. If $m=0$ or $d=0$ the assertion
follows from \eqref{eq:odd} or independence. Otherwise choose the
earliest maximizing $J$ and put $s=d+2J$. For $p<q$, either
$J=0$ or the increment at $J$ is positive and $J<(s-1)p$.
For $p\ge q$ the lemma applies at every degree. Therefore
\[
 M(n,k,p)=p^{k-2J}M(s,2J,p)
    \ge p^{k-2J}\frac{p^s}{512F_J}=\frac U{512}.
\]
The upper bounds are \eqref{eq:cond}.
\end{proof}

\section{Binomial estimates and the phase diagram}\label{sec:orders}

\subsection{The best tail for small success bias}

We record the factorial estimate used below. On $[i,i+1]$ the
trapezoidal error for $\log x$ is at most $1/i^2$, by the second
derivative bound. Summing gives
$\log(t!)=(t+1/2)\log t-t+O(1)$ for $t\ge1$.
For $Y\sim\Bin(s,p)$ and $0<j<s$, setting $x=j/s$ yields
\begin{equation}\label{eq:stirling}
 \Pr(Y=j)\asymp
 \frac{\exp(-s\KL{x}{p})}{\sqrt{s x(1-x)}} .
\end{equation}
In particular the maximum mass is $O(1/\sqrt{spq})$ uniformly.
Indeed for $spq\le2$ use the bound one. Otherwise a mode is within
one of $sp$, so both counts there are at least half their means.
Nonnegativity of the divergence follows by convexity.

Take $p<q$, $a=p/q$, $\beta=1-a$, $\mu=da/\beta$.
For every $j\ge0$, switching the parameter of the binomial gives
\begin{equation}\label{eq:tilt}
 F_j=a^d\sum_{l=0}^j a^{2l}\Pr\{\Bin(d+2j,p)=j-l\}.
\end{equation}
We claim that the unrestricted maximum satisfies
\begin{equation}\label{eq:best}
 \max_{j\ge0}F_j\asymp\frac{a^d}{1+\sqrt{da\beta}},
\end{equation}
and that the lower estimate holds already at $j=\lfloor\mu\rfloor$.

For the upper bound, \eqref{eq:tilt} gives $F_j\le a^d$, enough
when $da<2$. For $da\ge2$ take $J=J_0$. Since
$J\ge\mu-1/\beta\ge\mu/2$ and $J\le\mu$,
$s=d+2J$ satisfies $sp\ge J$ and $spq\ge J/2$. The maximum
mass bound and the sum of a geometric series give
\[
 F_J\ll\frac{a^d}{(1-a^2)\sqrt J}\ll\frac{a^d}{\sqrt{da\beta}}.
\]
Combining with $F_J\le a^d$ proves the upper estimate.

For the reverse bound take $j=\lfloor\mu\rfloor$, $s=d+2j$ and
$Y\sim\Bin(s,p)$. We have $sp-j=(q-p)(\mu-j)$, hence
$j<(s+1)p<j+1$ and $j$ is a mode. Since $\operatorname{Var}Y\le
j+1$, the Chebyshev argument of Section~\ref{sec:finite} gives
$\Pr(Y=j)\ge1/(8\sqrt{j+1})$. For $j>0$ and $0\le l\le\sqrt j/2$,
\[
 \frac{\Pr(Y=j-l)}{\Pr(Y=j)}
 =\prod_{i=0}^{l-1}\frac{(j-i)q}{(s-j+i+1)p}
 \ge\prod_{i=0}^{l-1}\left(1-\frac{2(i+1)}j\right)\ge\frac14.
\]
The denominator of each factor is at least $jq$ and exceeds the
numerator by $sp-j+i+p\le q+i\le2q(i+1)$. The product bound is
as before. Retain only $l\le1/(4\beta)$ as well, so
$a^{2l}\ge1-2l\beta\ge1/2$. Including zero gives at least
$\min(\sqrt{j+1},1/\beta)/4$ terms, also for $j=0$.
Therefore
\[
 F_j\ge\frac{a^d}{256\max(1,\beta\sqrt{j+1})}
     \ge\frac{a^d}{256(1+\sqrt{da\beta})}.
\]
This includes $d=0$, where the maximum is exactly one.

\begin{proof}[Completion of Theorem~\ref{thm:finite}]
When $m\le L\min(p,q)$, apply Lemma~\ref{lem:local} directly at
$L$ and use \eqref{eq:odd}. If $p\ge q$ and $m\ge Lq$, the
central probability bound above and independence give
$p^n\le M\le36p^n$, with $L=0$ immediate. For $p<q$,
$m\ge Lp$ is equivalent to $m\ge\mu$, so \eqref{eq:best} holds
for the capped maximum. Apply \eqref{eq:main}. At every smaller
cap the maximum is no larger, so the same lower estimate for $M$
remains valid.
\end{proof}

\subsection{Rates and the width of the loss}

For $x=m/L\le q$, $L>0$, the largest summand of $F_m$ is the
last one. Its logarithm is $-L\KL{x}{q}+O(\log(L+1))$ because
the mass at $m$ under parameter $x$ is between $1/(L+1)$ and
one. The likelihood ratio gives the exponential factor exactly,
including $x=0$. Summing costs at most a further factor $L+1$.
In the first range of \eqref{eq:orders} we obtain
\[
 -\log p-\KL{t}{q}=h(t)+t\log(q/p).
\]
The last two ranges give the other lines of \eqref{eq:rate}
since $d/n\to1-2t$ and $\log(1+\sqrt d)=o(n)$.
At $t=p<q$ use $\KL{p}{q}=(q-p)\log(q/p)$, and at $t=q$
use $\KL{q}{q}=0$. Thus sequences crossing a boundary infinitely
often have the same limit. This proves \eqref{eq:rate} on the
closed interval, including the endpoints.

For $p<q$ and any $s=d+2j>0$, the downward ratios in
\eqref{eq:tilt}, including the weights, are at most
$a^2 jq/((s-j+1)p)\le a$. Consequently
\begin{equation}\label{eq:geometric}
 a^d\Pr\{\Bin(s,p)=j\}\le F_j\le
 \frac{a^d}{1-a}\Pr\{\Bin(s,p)=j\}.
\end{equation}
Taking $s=L$, $j=m\ge Lp$, we have $x\in[p,1/2]$.
Equations \eqref{eq:stirling} and \eqref{eq:geometric} give
$F_m\asymp_p a^d L^{-1/2}\exp(-L\KL{x}{p})$.
Multiplying by $M/p^n$ from \eqref{eq:orders} proves
\eqref{eq:window}.

For fixed $p<q$, $\KL{x}{p}\asymp_p(x-p)^2$ on $[p,1/2]$ by its
second derivative $1/(x(1-x))$. On the upper side within
$O(\sqrt L)$ of $Lp$ one has $d/L\to q-p>0$.
As $2(m-Lp)=k-2np-b(1-2p)$, the ratio $M/B$ stays bounded
away from zero exactly when $(k-2pn)_+=O(\sqrt n)$, and tends to
zero exactly when $(k-2pn)/\sqrt n\to+\infty$. Necessity follows
by taking subsequences violating the respective condition. For
$p\ge q$ Lemma~\ref{lem:local} gives an absolute lower bound on
$M/B$ throughout.

\begin{example}[Exponential loss]\label{ex:loss}
If $p=1/4$ and $k/n\to3/4$, then
\[
 \lim\frac1n\log(B/M)=\KL{3/8}{1/4}
   =\frac18\log\left((3/2)^3(5/6)^5\right)>0.
\]
The square estimate therefore gives the wrong exponential rate.
The finite example $n=96$, $k=72$ already has $B/U>50$.
\end{example}

\section{Omitted sites and the stabilization horizon}\label{sec:omitted}

\subsection{The complementary formula and reflection}

In failure coordinates the target is zero. For a vertex with $k$
zeros let $T=(t_1,\ldots,t_d)$ be the positive grid sites where
the vertex does not vanish. The admissible tuples are exactly
\begin{equation}\label{eq:parity}
 1\le t_1<\cdots<t_d\le n,\qquad t_i\equiv i\pmod 2 .
\end{equation}
Indeed the sign at $t_i$ is $(-1)^{t_i-i}$. This parity and the
associated alternating interpolation are used in \cite[Section 3]{Osm}.
With $Z=\{1,\ldots,n\}\setminus T$, the dual polynomial is
$\prod_{z\in Z}(1-x/z)$. At $t_i$, the product of absolute
differences from all other positive grid sites is
$(t_i-1)!(n-t_i)!$. Cancelling the omitted factors gives
\[
 \binom n{t_i}\prod_{z\in Z}(1-t_i/z)
       =\prod_{j\ne i}\frac{t_j}{|t_i-t_j|}.
\]
Lemma~\ref{lem:vertex} therefore yields the exact formula
\begin{equation}\label{eq:cost}
 R_n(d,p)=1+\min_T\sum_{i=1}^d b_i(T),\qquad
 b_i(T)=(q/p)^{t_i}\prod_{j\ne i}\frac{t_j}{|t_i-t_j|}.
\end{equation}
The empty tuple has sum zero. The feasible sets are nested in $n$.
For odd $k$ the last site is at most $n-1$ and the same tuples
describe the even problem on $L$ trials. An omitted site refers
to a dual vertex. Some zeros of that vertex may also carry zero
primal mass.

\begin{lemma}[Reflection, Hermann]\label{lem:reflect}
For even $k$, optimal tuples for $p$ correspond bijectively to those
for $q$ by reversing the order and mapping $t$ to $n+1-t$.
\end{lemma}
\begin{proof}
We give the weight argument of \cite[Theorem 1, Lemma 2 and
Corollary 3]{Hermann} in these coordinates. Degree zero is immediate.
Let $Z'$ be the $k$ paired success zeros in $\{0,\ldots,n-1\}$.
Multiplying the interpolatory weights on $Z'\cup\{n\}$ by
$(n-x)/(nq)$ gives the unique weights on $Z'$ representing
$\Bin(n-1,p)$ through degree $k-1$. Conversely divide by the same
factor on $Z'$ and add the remaining signed mass at $n$.
The resulting weights integrate every polynomial $G$ of degree at
most $k$ by writing $G(x)=G(n)+(n-x)H(x)$. The weight at $n$
is positive since it equals the expectation of the feasible vertex.
Thus nonnegativity of the tilted weights is equivalent to optimality,
by Lemma~\ref{lem:vertex} and equality in the dual bound.
Reflection $x\mapsto n-1-x$ preserves the paired pattern and exchanges
the two tilted binomial laws. On the omitted failure sites this gives
the claimed map.
\end{proof}

\subsection{The last site of an optimal tuple}\label{sec:horizon}

Let $p<q$ and $d\ge1$. If an optimal tuple has last site
$s=t_d=d+2j$, its cost still attains the minimum at length $s$,
by nesting. Its success vertex there is positive at zero. Thus
Lemma~\ref{lem:step} (or $j=0$) gives
\begin{equation}\label{eq:nooutlier}
 j\le(s-1)p,\qquad (q-p)s\le d-2p,\qquad s<d/(q-p).
\end{equation}
This holds on every grid, even if several cost minimizers coexist.
The stabilized value of $R_n$ is the minimum in \eqref{eq:cost}
over all positive tuples without an upper cap. Indeed the minimum
is attained at a finite length by Section~\ref{sec:exact}, and every
competitor fits on some finite grid. Call the minimizers on this
unbounded grid infinite-grid minimizers. Then $N_d(p)$ is their
least last site.

\begin{proof}[Completion of Theorem~\ref{thm:reduce}]
For any infinite-grid minimizer with last site $s=d+2j$,
\eqref{eq:orders} at any sufficiently large cap gives
$R_s\ll_p a^{-d}\sqrt d$ with $a=p/q$. By \eqref{eq:nooutlier},
$j\le sp$ and Lemma~\ref{lem:local} gives
$R_s\ge 1/(512F_j)$. Hence \eqref{eq:geometric} implies
\[
 \Pr\{\Bin(s,p)=j\}\gg_p d^{-1/2}.
\]
Put $y=j/s$. The point mass is at most $\exp(-s\KL{y}{p})$
by changing parameter from $y$. Since $s\ge d$, this first forces
$y\to p$ as $d\to\infty$. Now \eqref{eq:stirling} improves the
upper bound by a factor $O_p(s^{-1/2})$, so $s\KL{y}{p}=O_p(1)$.
The second derivative bound gives $\KL{y}{p}\ge2(y-p)^2$.
Using $2s(y-p)=(q-p)s-d$ and \eqref{eq:nooutlier} proves
$s\ge d/(q-p)-O_p(\sqrt d)$ uniformly over these minimizers.
Taking the least $s$ proves \eqref{eq:horizon}.
\end{proof}

\subsection{A comparison with Wiener interpolation}\label{sec:wiener}

There is a second derivation of one fixed-bias subcase.
For $a=p/q<1$ and an optimal tuple $T$, let $L_i$ be its
cardinal polynomials and form
\[
 h(z)=a^d\left(1-\sum_i L_i(0)(z/a)^{t_i}\right).
\]
For $d\ge1$, interpolation of $1,x,\ldots,x^{d-1}$ shows that
$(z\,\mathrm d/\mathrm dz)^j h(a)=0$ for $0\le j<d$.
Thus $h(0)=a^d$, the zero at $a$ has multiplicity at least $d$,
and the sum of the absolute nonconstant coefficients is exactly
$a^d(R_n-1)$. The fixed repeated-point lower bound of Szehr and
Zarouf \cite[Section 3, Lemma 1 and Proposition 2]{SZ} therefore
implies $R_n-1\gg_a a^{-d}\sqrt d$. See also the multiplicity
convention and the Wiener formulation in Houache, Szehr and
Zarouf \cite[Section 2 and Proposition 2.1]{HSZ}. Their Theorem 1.1
concerns the supremum over spectra. The cap, parity and prescribed
repeated point in the present problem are additional constraints.
No harmonic-analysis estimate enters the proof of
Theorem~\ref{thm:finite}.

\section{Limiting geometry of the dual vertices}\label{sec:geometry}

We now prove the zero-law assertion of Theorem~\ref{thm:asym}.
The Krawtchouk equilibrium law is classical
\cite{DS}, as is the arcsine mixture for varying recurrence
coefficients \cite{KVA}. The second mixture below is the Meixner
law with geometric parameter $a^2$, as seen by substituting
$c=a^2$ in \cite[(5.1)--(5.2)]{WW}. We derive both formulas here.
The task for the discrete problem is to identify limits of actual
minimizers of \eqref{eq:cost}.

Use even $k$, replacing $n$ by $L$ via \eqref{eq:odd} if necessary.
For $0<a<1$ let
\begin{equation}\label{eq:meix}
 \nu_a=\Law\bigl(U_0(A+D\cos\Theta)\bigr),\quad
 A=\frac{1+a^2}{1-a^2},\quad D=\frac{2a}{1-a^2},
\end{equation}
where $U_0$ is uniform on $[0,1]$ independently of $\Theta$ in
\eqref{eq:lambda}. Write $\ell=A-D=(1-a)/(1+a)$ and
$R=A+D=1/\ell$. Denote Lebesgue measure on $[0,1]$ by $\omega$.

\begin{proposition}\label{prop:lattice}
Let $m/n\to t\in[0,1/2]$, $p$ fixed and $\delta=1-2t$.
The square zero measure converges to $2\Lambda_t$. For any sequence
of minimizing tuples, the omitted measure
$\eta_n=n^{-1}\sum_i\delta_{t_i/n}$ has the following weak limit
$\eta$.
\begin{enumerate}
\item If $t\le\min(p,q)$ then $\eta=\omega-2\Lambda_t$.
\item If $p<q$ and $t\ge p$, then
$\eta=\delta\,\Law(\delta Y)$ for $Y\sim\nu_{p/q}$.
\item If $p>q$ and $t\ge q$, then
$\eta=\delta\,\Law(1-\delta Y)$ for $Y\sim\nu_{q/p}$.
\end{enumerate}
The discrete zero limit is $\omega-\eta$. The formulas agree
at the common boundaries.
\end{proposition}

\subsection{The square and the density constraint}

In failure coordinates $y$, the normalized square root in
\eqref{eq:square} minimizes the squared norm among polynomials
taking value one at zero. Orthogonality to $y$ times each polynomial
of degree below $m$ follows by varying the minimizer. Since
\[
 y\Pr\{\Bin(n,q)=y\}=nq\Pr\{\Bin(n-1,q)=y-1\},
\]
the root polynomial is proportional to the degree-$m$ orthogonal
polynomial for $1+\Bin(n-1,q)$, for $m\ge1$. Its zeros are
the eigenvalues of the compression to degrees below $m$.
After division by $n$, the diagonal at $j$ is $A_{j/n}+O(1/n)$
and the entry on $(j-1,j)$ is $D_{j/n}/2$.

For a fixed power $h$, the diagonal entry of the matrix power is a
sum over closed walks of $h$ steps of length at most one. In the
trace divided by $n$, the $O(h)$ indices near either end contribute
$o(1)$ since the entries are bounded. Elsewhere the coefficients
within $h$ steps of $j$ can be replaced by their values at $s=j/n$
with uniform $o(1)$ error, by continuity. The sum of products
becomes the constant coefficient of
$(A_s+(D_s/2)(z+z^{-1}))^h$, the $h$th moment of
$\sigma_s=\Law(A_s+D_s\cos\Theta)$. The Riemann sum tends to the
moment of $\Lambda_t$. All measures have compact support and
bounded mass, so moment convergence implies weak convergence
by uniform polynomial approximation. Counting both copies
gives $2\Lambda_t$. This argument also covers $t=0$ by total mass.

For $0<x<1$, write
\[
 u_\pm=A_x\pm D_x=(\sqrt{q(1-x)}\pm\sqrt{px})^2 .
\]
Expanding shows
$D_s^2-(x-A_s)^2=(u_+-s)(s-u_-)$. Substitution in the arcsine
density gives
\begin{equation}\label{eq:density}
 \frac{\mathrm d\Lambda_t}{\mathrm dx}(x)=
 \frac1\pi\int_{[0,t]\cap(u_-,u_+)}
     \frac{\dd s}{\sqrt{(u_+-s)(s-u_-)}} .
\end{equation}
For $t\le\min(p,q)$ we have $t\le A_x$, the midpoint of the
integration band. The density is then at most $1/2$, and vanishes
outside $[A_t-D_t,A_t+D_t]$ by the same factorization. If
$t>\min(p,q)$ there is an open interval where $t>A_x$, near one
when $p<q$ and near zero when $p>q$. There the density exceeds
$1/2$. Any weak limit of distinct scaled lattice zeros has density
at most one, since an interval of length $v$ holds at most $nv+1$
sites. This already proves the necessity of the threshold.

\subsection{Two facts about logarithmic potentials}

For a compactly supported bounded density $\eta$ on the nonnegative
axis put
\[
 V_\eta(z)=\int\bigl(\log|z-y|-\log y\bigr)\dd\eta(y),
 \qquad z\in\mathbb C.
\]
Local integrability of the logarithm with a uniform density bound
makes this continuous, with $V_\eta(0)=0$.

\begin{lemma}[A moving node]\label{lem:log}
Let $h\to\infty$ and suppose the measures
$h^{-1}\sum_{t\in T}\delta_{t/h}$ stay in a fixed compact interval
and converge weakly to $\eta$. Then $\eta$ has density at most one.
For any choice of a single node $t_i/h\to x$,
\begin{equation}\label{eq:log}
 \frac1h\log b_i(T)\longrightarrow c x-V_\eta(x),
 \qquad c=\log(q/p).
\end{equation}
\end{lemma}
\begin{proof}
The spacing bound above applies at scale $h$. In the logarithm of
the product in \eqref{eq:cost} both $\log(t_j/h)$ and
$\log|t_i/h-t_j/h|$ omit $j=i$. Replace distances smaller than
$\epsilon$ by $\epsilon$. Uniform continuity and weak convergence
give the truncated integral, since deleting one bounded term costs
$o(1)$. For either singularity the omitted absolute logarithms
are bounded, for $0<\epsilon<1$, by
\[
 \frac2h\sum_{j=1}^{\lfloor\epsilon h\rfloor}|\log(j/h)|
 \le 2\epsilon(1+|\log\epsilon|).
\]
The density bound gives the same estimate for the limiting integral.
Letting $\epsilon\downarrow0$ proves \eqref{eq:log}, including for
an isolated node outside the support of the limiting measure.
\end{proof}

We use the elementary circle mean of $\log|z-\ee^{i\theta}|$,
which equals $\log\max(1,|z|)$. For $|z|<1$ integrate the logarithmic
power series, and for $|z|>1$ factor out $z$. At the boundary
rotation reduces to $z=1$, where passage to the limit follows by
domination by a constant plus $|\log|\theta||$ for
$-\pi\le\theta\le\pi$. Indeed for $1/2\le r\le1$ the squared
distance is $(1-r)^2+2r(1-\cos\theta)$.
In particular for $D>0$,
\begin{equation}\label{eq:circle}
 \E\log|x-A-D\cos\Theta|=\log(D/2)+
 \begin{cases}
 0,& |x-A|\le D,\\
 \arcosh(|x-A|/D),&|x-A|>D .
 \end{cases}
\end{equation}
This follows by factoring the quadratic in $\ee^{i\Theta}$
whose roots have product one and sum $2(x-A)/D$.

\begin{lemma}[Comparison at zero]\label{lem:compare}
Suppose $\eta,\nu$ are compactly supported bounded densities of
equal mass on $[0,\infty)$, with $\eta\le1$ and $\nu=1$ almost
everywhere on some $(0,\epsilon)$. If $V_\eta\ge V_\nu$ on
$K=\supp(\eta-\nu)_+$, then $\eta=\nu$.
\end{lemma}
\begin{proof}
If $K$ is empty, equality of masses suffices. Otherwise
$W=V_\eta-V_\nu$ extends harmonically across infinity because the
$\log|z|$ terms cancel and the remaining logarithms have convergent
expansions in $1/z$. Outside $K$, $W$ is superharmonic. In fact the
positive part has harmonic potential there and the negative part
is subtracted. The circle mean formula gives the mean inequality
directly on every disk disjoint from $K$. The complement of the
compact real set $K$ on the sphere is connected. A negative minimum
would occur in that complement and force constancy there by the
mean inequality, contrary to the boundary values. Hence $W\ge0$.
Now $0\notin K$ and $W(0)=0$. The same minimum principle implies
$W=0$ on the complement and by continuity everywhere. Expanding
at large positive real $z$ gives all positive moments of $\eta-\nu$
equal to zero. The masses agree, so polynomial approximation on a
compact interval proves equality of the measures.
\end{proof}

\subsection{Below saturation}

Assume first $0<t<\min(p,q)$ or $0<t=p<q$. Every weak
subsequential limit $\eta$ of $\eta_n$ has mass $1-2t$ and
density at most one. Subsequences exist by compactness on $[0,1]$.
For $c=\log(q/p)$, equations \eqref{eq:rate}, \eqref{eq:cost}
and \eqref{eq:log} show that
\begin{equation}\label{eq:constraint}
 V_\eta(x)\ge cx-\KL{t}{q}\quad (x\in\supp\eta).
\end{equation}
Indeed $b_i\le R_n$, $n^{-1}\log R_n\to\KL{t}{q}$, and each
point of the support is a limit of nodes by positive mass in
every neighborhood.

Put $\nu=\omega-2\Lambda_t$. By \eqref{eq:density} it has the
right mass, is nonnegative, and has density one outside
$[A_t-D_t,A_t+D_t]$ in $[0,1]$. This band avoids zero because
$A_t^2-D_t^2=(q-t)^2>0$. We show that
\begin{equation}\label{eq:band}
 V_\nu(x)=cx-\KL{t}{q}\qquad(A_t-D_t\le x\le A_t+D_t).
\end{equation}

For $s>0$ the log potential in \eqref{eq:circle} with parameters
$A_s,D_s$ is locally absolutely continuous in $x$. Its derivative
vanishes in the band and is
$\sgn(x-A_s)/\sqrt{(x-A_s)^2-D_s^2}$ outside. For $x$ interior
to the $t$-band, the nonzero terms for $0<s<t$ occur at $s<u_-$,
where the sign is $\sgn(x-q)$ by continuity from $s=0$.
Their integrated absolute value is
\[
 \int_0^{u_-}\frac{\dd s}{\sqrt{(u_--s)(u_+-s)}}
   =\log\frac{\sqrt{u_+}+\sqrt{u_-}}{\sqrt{u_+}-\sqrt{u_-}} .
\]
For example, substitute $w=\sqrt{(u_--s)/(u_+-s)}$. This
expression is locally integrable in $x$, justifying integration
of the derivatives by Fubini. Restoring the sign yields
$\tfrac12\log(px/(q(1-x)))$. Since
$V_\omega(x)=x\log x+(1-x)\log(1-x)$ on $[0,1]$,
the derivative of $V_\nu$ in the band is $c$.

The point $q$ lies in every $s$-band for $0<s<t$, since
$u_-(q)=0$ and $u_+(q)=4pq\ge t$. Equation \eqref{eq:circle}
gives the respective means of $\log|q-y|$ and $\log y$ under
$\sigma_s$ as $\log(D_s/2)$ and $\log(q(1-s))$, the latter
using $\sqrt{A_s^2-D_s^2}=q-s$. Thus
\[
 V_\nu(q)-cq=\log p-\int_0^t\log\frac{ps}{q(1-s)}\dd s
            =-\KL{t}{q}.
\]
Continuity proves \eqref{eq:band} through the band edges.
The positive part of $\eta-\nu$ is supported in the band and on
$\supp\eta$. Lemma~\ref{lem:compare} applies by
\eqref{eq:constraint}--\eqref{eq:band}, giving $\eta=\nu$.

At $t=q<p$ first use Lemma~\ref{lem:reflect}. The scaled reflection
tends uniformly to $x\mapsto1-x$, which also interchanges $p,q$
in \eqref{eq:lambda}. At $t=0$ the zero measures have limiting
mass zero. At $t=p=q=1/2$, \eqref{eq:density} gives density
$1/2$ on $(0,1)$ and the omitted mass tends to zero. This proves
the first part of Proposition~\ref{prop:lattice}.

\subsection{The saturated regime on the deficit scale}

For $p<q$ take $a=p/q$, $c=\log(1/a)$, so $\ell=q-p$ and
$R=1/(q-p)$ in \eqref{eq:meix}. We prove the following stronger
convergence on the scale of the number of omitted sites.
\begin{proposition}\label{prop:deficit}
If $d\to\infty$ and $\liminf n/d\ge R$, every sequence of optimal
tuples satisfies
\[
 \frac1d\sum_i\delta_{t_i/d}\ \Longrightarrow\ \nu_a,\qquad
 t_d/d\longrightarrow R .
\]
\end{proposition}
\begin{proof}
All scaled nodes lie in $[0,R]$ by \eqref{eq:nooutlier}. Also
$\limsup d^{-1}\log R_n(d,p)\le c$. To see this, by monotonicity
compare at $n'=\min(n,\lfloor Rd\rfloor)$. Then $n'/d\to R$,
so \eqref{eq:rate} at $k'/n'\to2p$ gives the bound, since
$R\KL{p}{q}=c$. Lemma~\ref{lem:log} at $h=d$ implies that any
weak limit $\eta$ satisfies
\begin{equation}\label{eq:outerconstraint}
 V_\eta(x)\ge cx-c\qquad (x\in\supp\eta).
\end{equation}

Write $X=A+D\cos\Theta$ as in \eqref{eq:meix}. Conditioning on
$X$ shows that $\nu_a$ has density $\E[\ind_{\{x<X\}}/X]$
for $x>0$. It is positive up to $R$ and equals one for $x<\ell$,
since $\E(1/X)=1/\sqrt{A^2-D^2}=1$ by the substitution
$\tan(\Theta/2)$. For $x>0$, equation \eqref{eq:circle} gives
\begin{equation}\label{eq:H}
 H(x)=\E\log|1-x/X|=-c+
 \begin{cases}
 0,&\ell\le x\le R,\\
 \arcosh(|x-A|/D),& x\notin[\ell,R].
 \end{cases}
\end{equation}
Here $\arcosh(A/D)=c$. Conditioning instead on $U_0$ and
substituting $v=x/U_0$ gives
\[
 V_{\nu_a}(x)=x\int_x^\infty H(v)\frac{\dd v}{v^2}.
\]
By integration by parts and $w=1/v$, using $\ell R=1$,
\begin{align*}
 \int_R^\infty\frac{H(v)+c}{v^2}\dd v
 &=\int_R^\infty\frac{\dd v}{v\sqrt{(v-\ell)(v-R)}}\\
 &=\int_0^\ell\frac{\dd w}{\sqrt{(\ell-w)(R-w)}}
   =\log\frac{\sqrt R+\sqrt\ell}{\sqrt R-\sqrt\ell}=c .
\end{align*}
It follows that
\begin{equation}\label{eq:outerpotential}
 V_{\nu_a}(x)
 \begin{cases}
 >cx-c,&0\le x<\ell,\\
 =cx-c,&\ell\le x\le R,\\
 <cx-c,&x>R.
 \end{cases}
\end{equation}
Indeed above $R$ part of the positive integral is lost, and below
$\ell$ a positive part is added, with $V_{\nu_a}(0)=0$ directly.
The positive part of $\eta-\nu_a$ is supported on
$[\ell,R]\cap\supp\eta$. By \eqref{eq:outerconstraint},
\eqref{eq:outerpotential} and Lemma~\ref{lem:compare},
$\eta=\nu_a$. This identifies every subsequential limit.
Positive mass arbitrarily near $R$ forces the largest scaled
node to tend to $R$, since \eqref{eq:nooutlier} excludes any
node above $R$.
\end{proof}

For $t\ge p$ and $p<q$ with $\delta>0$, we have
$n/d\to1/\delta\ge1/(q-p)$. Rescaling Proposition~\ref{prop:deficit}
gives $\delta\,\Law(\delta Y)$ on the original scale.
For $p>q$ use reflection, and for $\delta=0$ use the vanishing
mass. The full grid $\{1,\ldots,n\}$ after scaling converges to
$\omega$. Subtraction proves Proposition~\ref{prop:lattice}
and the claimed dichotomy. In particular at $t=p<q$ the two
expressions for the omitted law agree by uniqueness of the limit.
In odd degree the single extra zero has mass $O(1/n)$, so the
same conclusion holds on restoring the original grid.

\section{The excess above independence}\label{sec:excess}

The flat portion of the rate at $p>q$ hides a smaller quantity.
Assume $d\ge1$, $d/n\to\delta\in[0,\kappa]$ and $\kappa=p-q$.
By \eqref{eq:odd} we can work on the even grid, since the
normalized excess is unchanged and $L/n\to1$. Now set $a=q/p$,
$c=\log(p/q)$, $\ell=\kappa$ and $R=1/\kappa$. The parameters
$A,D$ in \eqref{eq:meix} then equal those of Theorem~\ref{thm:asym}.

First suppose $\delta>0$. By reflection the numbers
$(n+1-t_i)/d$ have empirical probability measure tending to $\nu_a$
and each lies in $[0,R]$ by \eqref{eq:nooutlier}. In the original
coordinates $\eta=\delta\,\Law(1-\delta Y)$, $Y\sim\nu_a$,
and substitution gives
\[
 V_\eta(1-\delta y)
   =\delta\bigl(V_{\nu_a}(y)-V_{\nu_a}(1/\delta)\bigr).
\]
This remains valid at $\delta=\kappa$ by integrability of the
endpoint logarithm. For any reflected node converging to $y$ on
the deficit scale, \eqref{eq:log} with log bias $-c$ gives
\[
 \frac1n\log b_i(T)\longrightarrow
 -c+\delta V_{\nu_a}(1/\delta)+\delta(cy-V_{\nu_a}(y)).
\]
The last parenthesis has maximum $c$ on $[0,R]$ by
\eqref{eq:outerpotential}. The maximum is attained on the band
$[\ell,R]$ of positive limiting mass. Compactness along maximizing
nodes gives the upper estimate, and choosing nodes tending to an
interior band point gives equality. Since the logarithm of the sum
in \eqref{eq:cost} differs from the largest logarithm by at most
$\log d$, the negative rate of $R_n-1$ is
\begin{equation}\label{eq:rateV}
 I_p(\delta)=(1-\delta)c-\delta V_{\nu_a}(1/\delta).
\end{equation}
This expression vanishes at $\kappa$. Differentiating the integral
for $V_{\nu_a}$ gives $V_{\nu_a}(x)-xV_{\nu_a}'(x)=H(x)$.
Hence $I_p'(\delta)=-c-H(1/\delta)$ for $0<\delta<\kappa$.
Integration using \eqref{eq:H} proves \eqref{eq:excess} there and
at $\kappa$. Since $V_{\nu_a}(x)=\log x+O(1)$ at infinity, the
continuous extension has value $c$ at zero. The integral there
converges because its integrand is $O(1+|\log u|)$.

For $d=o(n)$ with $d\ge1$ a separate argument is needed.
Reflection and \eqref{eq:nooutlier} put every original node at
$n-O_p(d)$, eventually at least $n/2$. Then each product in
\eqref{eq:cost} is at least one, and
\[
 \prod_{j\ne i}\frac{t_j}{|t_i-t_j|}
 \le\frac{n^{d-1}}{(i-1)!(d-i)!}
 \le\frac{(2n)^{d-1}}{(d-1)!}=\exp(o(n))
\]
uniformly in $i$, by the factorial bounds and
$d\log(n/d)=o(n)$. The exponential weights thus give rate $c$,
also for bounded positive $d$. When $k=n$ the excess is exactly
zero, explaining the exclusion of that case.

Finally, as $u\uparrow\kappa$,
$1/u-1/\kappa\sim(\kappa-u)/\kappa^2$ and
$\arcosh(1+v)\sim\sqrt{2v}$ as $v\downarrow0$. Since
$A+D=1/\kappa$, integration gives \eqref{eq:onset}. This is an
expansion of the limiting rate function. A finite-size limit with
$\delta$ moving toward $\kappa$ would require a uniform remainder.

\section{Small degrees and integer rounding}\label{sec:small}

For this section let $X\sim\Bin(n,p)$, $V=npq$ and
$u=\sqrt{m/V}$. Work on the space of real polynomials of degree
at most $m$ with its binomial $L^2$ norm. We take $m\ge1$ and
$u\to0$. Then $m/n=pq\,u^2\le u^2/4$ and eventually $m+1\le n$.
The case $m=0$ of \eqref{eq:small} is exact.

\subsection{Centering and the norm gap}

We use the shift and centering method of Osmonaj
\cite[Lemma 6.1]{Osm}, with a forward translation. Let
$\Delta P(x)=P(x+1)-P(x)$ and $T K_j^n=K_{j-1}^n$ with
$K_{-1}^n=0$. In the orthonormal basis the nonzero entries and
the norm are
\[
 T_{j-1,j}=\sqrt{\frac j{(n+1-j)pq}},\qquad
 \tau=\norm T=\sqrt{\frac m{(n+1-m)pq}}.
\]
Translation multiplies the generating function by $(1+qz)/(1-pz)$.
Thus $\Delta=T(I-pT)^{-1}$ by a finite nilpotent series, whence
\begin{equation}\label{eq:shift}
 \tau=O(u),\qquad
 \norm\Delta\le\frac{\tau}{1-p\tau}=O(u),\qquad
 \norm{\Delta-T}=O(u^2).
\end{equation}
In particular $\E[P(X)P(X+1)]\ge(1-\norm\Delta)\norm P^2>0$
for nonzero $P$ once $u$ is sufficiently small. This establishes
positivity for all denominators in \eqref{eq:perturb}.

Take an optimal even vertex before normalization,
$f(x)=P(x)P(x+1)$, and put $J=(P+P(\cdot+1))/2$.
Then $J(n)^2\ge f(n)>0$ and
$\norm J^2=\E f(X)+\norm{\Delta P}^2/4$. Thus
\[
 B\le\norm{J/J(n)}^2
 \le M\left(1+\frac{\norm\Delta^2}{4(1-\norm\Delta)}\right).
\]
This proves \eqref{eq:small} in even degree. For odd degree apply
it at $L$ using \eqref{eq:odd}. There is also a quantitative
statement for the even dual optimizers. Let $J_*$ be the normalized
square root from \eqref{eq:square}. The difference
$J/J(n)-J_*$ vanishes at $n$, so it is orthogonal to $J_*$ by
the evaluation formula. Pythagoras and $M\le B$ give
\begin{equation}\label{eq:closeness}
 \norm{J/J(n)-J_*}^2=O(m/V)B .
\end{equation}

\subsection{The leading cost of a one-sided change}

The pair product of \cite[(4.1)]{PYY} corresponds to
$P(x)=\prod_i(x-a_i-1)$ and the perturbed square is $P(x+1)^2$.
Here $a_i=n-1$ is permitted, unlike a normalized endpoint vertex.
For every unit polynomial of degree at most $m$, \eqref{eq:shift}
gives the uniform expansion
\begin{align}
 \frac{\E P(X+1)^2}{\E[P(X)P(X+1)]}
 &=1+\frac{\langle P,\Delta P\rangle+\norm{\Delta P}^2}
              {1+\langle P,\Delta P\rangle}\notag\\
 &=1+\langle P,TP\rangle+O(u^2).\label{eq:rayexp}
\end{align}
Scalar normalization leaves this ratio unchanged. Let $A$ be the
compression of multiplication by $x-np$ to degrees through $m$,
and let $\mathcal H_{m+1}$ have zero diagonal and off-diagonal
$\sqrt j$ on edge $(j-1,j)$. The recurrence in
Section~\ref{sec:moment} gives
\begin{equation}\label{eq:operator}
 \norm{T+T^*-A/V}=O(u^2),\qquad
 \norm{A/V-\mathcal H_{m+1}/\sqrt V}=O(u^2).
\end{equation}
Indeed the diagonal of $A$ is $j(q-p)$ and its off-diagonal
entries are $\sqrt{j(n+1-j)pq}$. After division by $V$ the latter
equal $\sqrt{j/V}\sqrt{1-(j-1)/n}$, whereas the entries of $T$
use the reciprocal square root. Each off-diagonal discrepancy
is $O((m/n)u)$, and the diagonal is bounded by $m/V$.
The norm of each symmetric difference is bounded by the maximum
absolute row sum.

Expansion of the successive characteristic determinants gives
$H_0=1$, $H_1=x$ and $H_{j+1}=xH_j-jH_{j-1}$. This is the
monic probabilists' Hermite recurrence, so the top eigenvalue of
$\mathcal H_{m+1}$ is $\gamma_{m+1}$. Taking Rayleigh quotients
in \eqref{eq:operator} proves the upper estimate in
\eqref{eq:hermite}. It also shows that a top unit eigenvector of
$A$ attains that expansion up to $O(u^2)$ among real polynomials.
The remaining question is whether integral, separated roots can
give the same leading term.

\subsection{Rounding the extremizing eigenpolynomial}

Let $\rho_1<\cdots<\rho_{m+1}$ be the roots of $K_{m+1}^n$.
By the compression argument, $Q_i(x)=\prod_{j\ne i}(x-\rho_j)$
are pairwise orthogonal eigenpolynomials of $A$ with eigenvalues
$\rho_i-np$. The row sum bound gives
\[
 |\rho_i-np|\le m+2\sqrt{mV}=o(V).
\]
Since $np,nq\ge V\to\infty$, these roots are eventually at least
two units from either grid endpoint.

Let $\partial$ denote ordinary differentiation on our polynomial
space. Taylor translation gives $\partial=\log(I+\Delta)$ as a
finite nilpotent series. Thus $\norm\partial=O(u)$ by
\eqref{eq:shift}. For a monic real-rooted polynomial
$Q=\prod_i(x-\eta_i)$ of degree at most $m$, let $Q_{\widehat i}$
omit its $i$th factor. Expanding the two derivatives cancels every
cross term in the identity
\[
 \sum_i Q_{\widehat i}^2=(Q')^2-QQ''.
\]
Taking expectations and applying Cauchy--Schwarz yields
\begin{equation}\label{eq:delete}
 \sum_i\norm{Q_{\widehat i}}^2\le C_0\norm Q^2,\qquad
 C_0=2\norm\partial^2=O(u^2).
\end{equation}
Write $Q_{ij}$ for the monic product omitting $\rho_i,\rho_j$.
For $i\ne j$, orthogonality and \eqref{eq:delete} imply
\[
 |\rho_i-\rho_j|\norm{Q_{ij}}=\norm{Q_i-Q_j}\ge\norm{Q_i},
 \qquad \norm{Q_{ij}}\le\sqrt{C_0}\norm{Q_i}.
\]
All gaps therefore eventually exceed four.

Choose $Q=Q_{m+1}$, omitting the largest root. Round each root
independently to one of its neighboring integers with expectation
equal to the original root. Integral roots stay fixed. Each new
root is in $\{1,\ldots,n\}$ and all gaps are at least two. Denote
the rounded monic product by $P$. In the expansion of $P-Q$
in the centered rounding errors, different subsets are orthogonal
under rounding expectation, by independence. Each error has
variance at most $1/4$. Iterating \eqref{eq:delete} over ordered
deletions counts each subset of size $l$ exactly $l!$ times, so
\begin{align*}
 \E_{\mathrm{round}}\norm{P-Q}^2
 &\le\sum_{l=1}^m4^{-l}\sum_{|S|=l}\norm{Q_{\widehat S}}^2\\
 &\le\sum_{l=1}^m\frac{(C_0/4)^l}{l!}\norm Q^2
 \le(\exp(C_0/4)-1)\norm Q^2 .
\end{align*}
Some admissible rounding hence has relative norm error $O(u)$.
It can also be chosen successively by minimizing the conditional
expected squared error at each step. The unit normalizations differ
by $O(u)$, so their quadratic forms in \eqref{eq:rayexp} differ
by $O(u^2)$ since $\norm T=O(u)$. Subtracting one from the
rounded roots gives legal $a_i$ in \eqref{eq:perturb}. This
attains the leading term and proves \eqref{eq:hermite}.

Finally $\gamma_{m+1}\le2\sqrt m$ by row sums. Testing the unit
vector constant on the last $l=\lfloor\sqrt m\rfloor$ entries
and zero elsewhere gives a lower bound
$2(1-1/l)\sqrt{m-l+1}$. Hence if also $m\to\infty$,
$\mathcal R_{n,m,p}=1+(1+o(1))\sqrt{m/V}$. This completes the
proof of Theorem~\ref{thm:asym}.

\section{Fair bias and matched query power}\label{sec:fair}

\begin{proof}[Proof of Theorem~\ref{thm:fair}]
Set $m=r$, $p=q=1/2$. The upper bound is \eqref{eq:square}
with $W=M_r$. The case $m=0$ is exact. Write
$N=n+1$, $d=n-2m$ and use the notation of \eqref{eq:gram}.
Every fair binomial point mass is at most $1/\sqrt N$.
For even $n$ this follows by induction from $n=0$, since the
ratio of the central masses at $n+2$ and $n$ is
$(n+1)/(n+2)\le\sqrt{(n+1)/(n+3)}$. For odd $n$ the maximum
equals the central mass at $n+1$.

If $d+1<\sqrt N/2$, symmetry leaves at most $d$ middle sites
between the two tails, whence
\[
 F_m\ge\frac12-\frac d{2\sqrt N}\ge\frac14.
\]
Thus independence suffices. In the complementary range
\[
 e=1-\frac m{N-m}=\frac{2(d+1)}{N+d+1}
 \ge\frac1{\sqrt N+1/2},\qquad Ne^2\ge4/9 .
\]
In \eqref{eq:parts} the summation identity holds for every $e$,
and now $e_j-e_{j+1}=N/((N-j)(N-j-1))\le4/N$.
For $R=v_m^2/W$ this gives $R^2\le Z^2\le eR+4/N$.
Thus $(R/e)^2\le R/e+9$ and $R/e\le4$.

The cross term in \eqref{eq:gram} vanishes and $E=\sum_j e_j y_j^2$.
Weighted Cauchy--Schwarz applied to \eqref{eq:endpoints} gives
\[
 P(n)^2\le E\sum_j v_j^2 e_j=RWE,\qquad
 P(n+1)^2\le E\sum_j v_j^2 a_j^2/e_j\le4WE/e .
\]
Consequently $P(n)P(n+1)\le 2\sqrt{R/e}\,WE\le4WE$ for
each paired vertex. Normalization proves the lower bound.
Equation \eqref{eq:small} gives the stated asymptotic.
\end{proof}

\begin{corollary}[Construction C4 of Shen and Choi]\label{cor:C4}
The optimal matched query power of the linear program in
\emph{Oracle Distillation} satisfies
\[
 \frac1{4M_r}\le\eta_{\mathrm{C4}}\le\frac1{M_r},\qquad
 \eta_{\mathrm{C4}}M_r=1-O(r/n)\quad(r=o(n)).
\]
\end{corollary}
\begin{proof}
In \cite[(20)--(23), (31) and Table II]{SC} the program maximizes
the mass $p_0$ of weight zero over probabilities $p_w$ on
$\{0,\ldots,n\}$. Its constraints prescribe the fair binomial
expectations of the binary Krawtchouk polynomials of orders zero
through $2r$. These are a basis of the polynomials of degree at
most $2r$, since the degrees are distinct. Equivalently the fair
expectations of all positive orders vanish, as follows by averaging
the generating function $(1-z)^w(1+z)^{n-w}$ over fair weights.
The exchangeability argument of Section~\ref{sec:moment} and
complementation give $\eta_{\mathrm{C4}}=M(n,2r,1/2)$.
Theorem~\ref{thm:fair} applies, with $r=0$ interpreted as the
mass-only program.
\end{proof}

For growing sublinear $r$, Table II of \cite{SC} gives a lower
bound $M_r^{-(1+o(1))}$, and for linear $r$ in the indicated
small-density range it allows an exponential loss. The corollary
replaces those losses by at most four for every admissible $r$.
It sharpens the guarantee for the linear program. It supplies no
closed-form state preparation procedure and makes no assertion
about query power outside this program.

\section{What the comparisons determine}\label{sec:limits}

The four questions of PYY \cite[Section 6]{PYY} have different
answers at different scales.
\begin{enumerate}
\item The first asks for the value outside the original small-degree
range. Theorem~\ref{thm:finite} gives the order with absolute
constants over all parameters. Theorem~\ref{thm:reduce} gives
an exact reduction in the region where conditioning shortens the
problem. A closed expression for all finite values remains open.
\item For the ratio to the relaxed optimum, \eqref{eq:window}
gives the exponential loss and transition width, and
\eqref{eq:small} gives convergence to one at small degrees.
An exact general ratio or an equivalent throughout the linear
regime remains open.
\item For similarity, Proposition~\ref{prop:lattice} resolves
a dual zero-counting formulation and \eqref{eq:closeness} gives
a norm comparison at small degrees. Weak convergence of roots
does not determine local interpolation weights. Similarity of
the primal optimizing laws remains open.
\item For the one-sided perturbation, \eqref{eq:hermite} gives the
sharp first-order asymptotic with integral roots for $m=o(npq)$.
The exact best ratio at positive limiting $m/(npq)$ remains open.
\end{enumerate}
In particular the two costs in \eqref{eq:small} and
\eqref{eq:hermite} can differ in order. Centering removes a linear
term that survives when all pairs move in the same direction.

\appendix

\section{An elementary estimate from gaps in the grid}\label{app:gaps}

There is a shorter route to exponential accuracy that bypasses the
tridiagonal estimate. Write $\mathcal H_s=\sum_{i=1}^s1/i$ in this
appendix, including $\mathcal H_0=0$.
Take a monic minimizing success product and strip off the maximal
initial string of zeros $0,\ldots,z-1$. Then $s=n-z=d+2j$ for
some $0\le j\le m$ and
\begin{equation}\label{eq:gaps}
 M\ge\frac{p^n}{(2+\mathcal H_s)F_j}
       \ge\frac{U}{2+\mathcal H_n}.
\end{equation}
To see this, write the unnormalized product as
$x(x-1)\cdots(x-z+1)f(x-z)$. Cancelling factorials reduces its
normalized expectation to $p^z\E_{s,p}f/f(s)$. If $s=0$ we are
done. Otherwise the nonzero grid sites $T$ of $f$ contain both
$0$ and $s$. Replace each pair $(x-a)(x-a-1)$ by
$(x-a-1/2)^2$ to get a square $g$. Write
$W_i(h)=\binom si p^i q^{s-i}h(i)$.

At a nonzero site, a pair whose nearer end has distance $l\ge1$
contributes a ratio $1+1/(4l(l+1))$. There are at most two pairs
per distance, so $1\le g(i)/f(i)\le\exp(1/2)<2$. At a zero $i$
the corresponding pair contributes $1/4$ to $g(i)$, its mate is
one unit away, and the other factors satisfy the same ratio bound.
Using the full product of grid distances gives
\begin{align*}
 W_i(f)&=\frac{s!p^iq^{s-i}}{\prod_{u\in T\setminus\{i\}}|i-u|}
                   &&(i\in T),\\
 W_i(g)&\le\frac{s!p^iq^{s-i}}{2\prod_{u\in T}|i-u|}
                   &&(i\notin T).
\end{align*}
For consecutive nonzeros $l<r$ the function
\[
 v(x)=\frac{s!p^xq^{s-x}}{\prod_{u\in T\setminus\{l,r\}}|x-u|}
\]
is log-convex on $[l,r]$, since the second derivative of its
logarithm is a sum of reciprocal squares. Its endpoint values
are $(r-l)W_l(f)$ and $(r-l)W_r(f)$. The chord bound gives
\[
 W_i(g)\le\frac12\left(\frac{W_l(f)}{i-l}
                    +\frac{W_r(f)}{r-i}\right)\qquad(l<i<r).
\]
Each nonzero borders at most two gaps. Summation yields
$\E_{s,p} g\le (2+\mathcal H_s)\E_{s,p} f$. Now $g(s)\ge f(s)$,
so applying \eqref{eq:square} to $g$ proves \eqref{eq:gaps}.

\section{Finite certificates}\label{app:checks}

\subsection{Strict inequalities and stable values}

At $(n,k,p)=(4,2,1/2)$, the success polynomial $(x-1)(x-2)/6$
and masses $(1/3,1/2,1/6)$ at $(1,2,4)$ give the common objective
$1/6$, whereas $B=U=1/5$. The same bounds at length five are
attained at $1/6$. For the example $(12,8,1/4)$ of Section~1, the
success zeros are $0,1,2,3,4,5,7,8$. In that order followed by
site $12$, an attaining vector of weights is
\[
 \frac{1}{655360}
 (20115,88560,131472,213840,66825,118800,14256,1485,7).
\]
The entries sum to one after normalization and their binomial
moments through order eight are $\binom{12}j4^{-j}$. The dual
product vanishes at all the displayed sites except $12$, so its
normalized expectation is the last mass. Formula \eqref{eq:bounds}
gives the two larger values in Section~1.

For $p=1/4$ the following tuples certify exact stabilization,
where $s=t_d$, $R_j=R_j(d,1/4)$ and $R_\infty$ is the common
value from $s$ onward.
\begin{center}
\begin{tabular}{clrrr}
\toprule
$d$ & $T$ & $b_0$ & $R_\infty$ & $R_{s-1}$\\
\midrule
4 & $1,2,3,6$ & 9 & $896/5$ & $256$\\
6 & $1,2,3,4,5,10$ & 15 & $45056/21$ & $16384/7$\\
8 & $1,2,3,4,5,6,9,14$ & 20 & $14467072/715$ & $229376/11$\\
9 & $1,2,3,4,5,6,7,10,15$ & 23 & $10289152/143$ & $7798784/99$\\
\bottomrule
\end{tabular}
\end{center}

Here are the details of the certificates. Set $a=1/3$ and
$H(x)=\sum_i(-1)^{t_i+1}a^{-t_i}L_i(x)$ for the cardinal
polynomials on $T$. The signs align at zero by \eqref{eq:parity},
so $1+H(0)=1+\sum_i b_i(T)$. For any $n\ge s$ define the
failure-count weights
\begin{equation}\label{eq:weights}
 w_x=\binom nx p^n\bigl(a^{-x}+(-1)^x H(x)\bigr),
       \qquad 0\le x\le n .
\end{equation}
The alternating sum $\sum_x(-1)^x\binom nx G(x)$ vanishes for
every polynomial of degree less than $n$, since it is a signed
$n$th forward difference. Apply this to $H$ times each polynomial
of degree at most $n-d$. The weights thus have the required moments,
including total mass. For positivity at $x\ge1$ it suffices to
check $1+(-a)^x H(x)\ge0$. Direct substitution below $b_0$
gives 63 inequalities across the four rows. For $x\ge b_0>s$,
\[
 a^x|H(x)|\le a^x x^{d-1}
   \sum_i\frac{a^{-t_i}}{\prod_{j\ne i}|t_i-t_j|}.
\]
In each row the right side at $b_0$ is at most one and
$a(1+1/b_0)^{d-1}<1$, so the bound decreases. This proves
attainment at every $n\ge s$. For the costs at length $s-1$,
enumerate $t_i=i+2v_i$ with
$0\le v_1\le\cdots\le v_d\le\lfloor(s-1-d)/2\rfloor$ in
\eqref{eq:cost}. The 108 tuples in total give the strict
comparisons displayed. Monotonicity now gives
$N_d=6,10,14,15$, respectively.

\subsection{Reproducible arithmetic checks}

The accompanying \texttt{verify\_certificates.py} uses integers
and rational numbers. It reconstructs primal interpolation weights
and checks all binomial moments for 630 triples with $1\le n\le12$.
A separate enumeration takes $1\le d\le12$, $0\le2m\le16-d$,
all reduced biases of denominator at most ten, and the additional
biases $i/(d+2i-1)$ for $1\le2i\le16-d$. It evaluates every
paired product, comparing \emph{all} maximizing indices. There are
$135278$ products in $2145$ triples, including $145$ tied maxima,
$487$ triples with largest maximizer below $m$ and $1361$ strict
inequalities $M<U$.

Further tests include extreme biases, the fair ratio through
$n=20$, exact tridiagonal entries and rational elimination pivots,
the central likelihood inequalities, the gap estimate and the
contact moments of the two omitted laws. Direct enumeration in
\eqref{eq:perturb} gives $5/4$, $683/500$, $180/103$ for
$(n,m,p)=(25,1,1/2),(40,2,1/3),(24,3,1/2)$, respectively.

An auxiliary test of \eqref{eq:weights} uses six finite
interpolation examples related to \cite{SZ}. For $d\ge2$ remove
the constant at infinity from
$(1-z^2)(z-a)^{d-2}/(1-az)^d$. The resulting proper rational
function has coefficients $(-1)^d a^x H(x)$ with $\deg H<d$,
by expansion in powers of $(1-az)^{-1}$. Dividing $H$ by the
largest $a^x|H(x)|$ over $1\le x\le n$ enforces the signs in
these examples. The negative test adds $x^4$ before this division
at $n=12$, $d=4$, $a=1/3$. Moments through seven survive but the
eighth binomial moment changes by $360855/2136997888$. These
checks test finite identities independently of the proofs of the
uniform bounds and limits.

\end{document}